\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=22mm,bottom=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,tikz}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{HTML}{143C69}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=ink,
 pdfauthor={Samuil Petkov},
 pdftitle={Explicit Density Bounds for a Single-Source Sandpile on the Infinite Percolation Cluster}]{hyperref}
\newcommand{\Z}{\mathbb Z}

\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\dd}{\mathrm d}
\newtheorem{claim}{Proposition}
\newtheorem{lemma}[claim]{Lemma}
\begin{document}
\begin{center}
{\Large\bfseries Explicit Density Bounds for a Single-Source Sandpile\\[3pt]
on the Infinite Percolation Cluster\par}
\vspace{9pt}
{\large Samuil Petkov\par}
{\small Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France\par}
{\small 15 December 2026\par}
\end{center}

\begin{abstract}
Start with all the grains at one vertex of the infinite bond percolation
cluster. Once the pile stabilizes, how many grains remain per cluster
vertex in its interior? If the mean degree on the cluster is $2m$,
counting edges gives a lower bound of $m$ and stability gives an upper
bound of $2m-1$. We improve both bounds by explicit positive amounts
at every supercritical opening probability below one.
The reason can already be seen on a square joined to the rest of the
cluster at one corner. With the source outside the square, the other
three vertices can hold at most two grains between them, although
each has room for one. Attach a leaf to the opposite corner and let
all five vertices topple. The four vertices away from the attachment
point now hold one grain more than the number of edges between them.
Short ladders improve both counts. Pairing exits by reflection gives
an estimate for each possible point of attachment.
The upper bound applies to every weak limit of the grain measures.
For the lower bound throughout the limiting ball we use the interior
toppling conclusion of Bou-Rabee's ball theorem.
\end{abstract}

\section{Density per Vertex}

A grain can travel only along an open bond. We open each
nearest-neighbour bond of $\Z^d$ independently with probability
$p$, where $d\ge2$ and $p_c(d)<p<1$. Here $p_c(d)$ is the critical
probability for bond percolation. The infinite open cluster $V$ is
almost surely unique by the Burton--Keane argument~\cite{BK},
in its bond version~\cite[Theorem~5.22]{Grimmett}. Write $q=1-p$ and
let $\deg(x)$ count open bonds at $x$. To compare a grain count
per unit volume with an edge count per cluster vertex, we need the
fraction of sites in $V$ and half the mean degree there,
\[
  \theta=\PP(0\in V),\qquad m=\tfrac12\EE[\deg(0)\mid 0\in V].
\]
Place $n$ grains at a fixed source $o\in V$ and leave every other vertex empty.
A vertex $x$ with at least $\deg(x)$ grains may topple, sending one grain along
each incident open bond. Write $h_n(x)$ for the final stable height and
$u_n(x)$ for the number of topplings at $x$, called the odometer.
The Abelian property makes both quantities independent of the order
of legal topplings~\cite{Dhar,BR}. Section~2 proves that this pile
stabilizes after finitely many topplings.

Bou-Rabee, Cooperman and Dario~\cite[Conjecture~6.1]{BCD} predicted a
ball with constant limiting density. At scale $R=n^{1/d}$, Bou-Rabee's
Theorem~1.1(a)~\cite{BR} gives such an open ball $D$ about zero.
Write $\rho$ for the number of grains per unit of ambient volume in $D$.
Almost surely the grain measures satisfy
\begin{equation}\label{scale}
 \mu_n=\frac1n\sum_{x\in V}h_n(x)\,\delta_{(x-o)/R}
 \ \Longrightarrow\ \rho\,\mathbf 1_D(y)\,\dd y
\end{equation}
in the weak topology. We also use the second conclusion of the theorem. For each closed
cube $J$ inside $D$, all cluster vertices in $o+RJ$ eventually topple.
Spatial ergodicity gives $\theta$ cluster vertices per unit volume.
The mean number of grains per cluster vertex in the interior is
therefore $\lambda=\rho/\theta$.

There are two simple estimates for this mean. In the cube, each
internal edge accounts for at least one grain. Of its two endpoints,
the first to finish toppling receives a grain from the last toppling
of the other. At the same time, a stable vertex holds at most its
degree minus one. Averaging gives the bounds $m$ and $2m-1$.
Where can either count be strict?

Consider a square joined to the rest of the cluster at a single corner,
its \emph{root}. Keep the source outside the attachment and suppose
that every vertex in it has toppled. The other three vertices have
room for three grains but hold just two. Add a leaf to the corner
opposite the root. The leaf ends up empty and its neighbour gains
two grains, although we have added only one edge. The bare square
thus improves the upper bound and the square with a leaf improves
the lower bound. A two-by-four ladder improves both.

\begin{claim}\label{main}
The factors $A,B,C$ correspond to the bare square, the square
with a leaf and the ladder, respectively. They account for the choice
of axes and the prescribed bonds. The cost of reaching infinity
from the root while avoiding the other vertices of the attachment
is estimated in Section~4. Put
\[
 A=\binom d2 p^4 q^{6d-6},\qquad
 B=\binom d2(2d-2)p^6q^{8d-8},\qquad
 C=d(d-1)p^{10}q^{14d-17}.
\]
For $N=4,8$ set $g_N=(1-(1-1/N)q^{2d})^{-1}$ and put
$a=\min\{2,q^{-1}\}$. Define
\begin{equation}\label{bound}
 \lambda_-=m+g_4 B+g_8 C,\qquad
 \lambda_+=2m-1-g_4 A-a g_8 C.
\end{equation}
A second estimate counts the possible exits from each root
separately. For this estimate put
\[
 T=d+3,\qquad \beta=\frac{p^T}{1-q^{2d}},\qquad
 \alpha=\max\{g_4,4\beta/p\},
\]
\[
 \alpha_-=\max\{g_8,4(1+2/q)\beta\},\qquad
 \alpha_+=\max\{a g_8,4(2+1/q)\beta\}.
\]
Under the two conclusions of Bou-Rabee's theorem above, we have
\begin{equation}\label{sharp}
\begin{aligned}
 \lambda_-\ \le\ \lambda_-^*
   &:=m+\alpha B+\alpha_- C\ \le\ \lambda,\\
 \lambda\ \le\ \lambda_+^*
   &:=2m-1-\alpha A-\alpha_+ C\ \le\ \lambda_+ .
\end{aligned}
\end{equation}
Independently of the ball theorem, with $s_p=(1-p^3)^{2d-2}(1-p^9)$,
\begin{equation}\label{degree}
 \max\left\{1+(d-1)g_4 p^4,\frac{dp}{1-q^{2d}}\right\}
 \ \le\ m\ \le\ dp+\frac{dq\,s_p}{1+(2d-1)s_p}\ \le\ dp+\frac q2 .
\end{equation}
For fixed $d$ as $p\uparrow1$,
\begin{equation}\label{expansion}
 m=dp+dp\,q^{2d}+d p^2(2d-1-q)q^{4d-2}+O_d(q^{6d-4}).
\end{equation}
\end{claim}

Since $s_p<1$, the last inequality in~\eqref{degree} is strict.
Using $g_4,g_8,a>1$ in~\eqref{bound} gives
\[
 \boxed{\quad m+B+C < \lambda < 2m-1-A-C < (2d-1)p-A-C.\quad}
\]
As $p\uparrow1$ at fixed $d$, the ladder terms in~\eqref{sharp} have
order $q^{14d-18}$, smaller than either square term. Since $\alpha\to4$,
\[
 \lambda_-^*-m\sim 4\binom d2(2d-2)q^{8d-8},\qquad
 2m-1-\lambda_+^*\sim 4\binom d2 q^{6d-6}.
\]
The endpoints $\lambda_-^*,\lambda_+^*$ tend to $d$ and $2d-1$.
These estimates leave the limit of $\lambda$ undetermined.
Section~\ref{bulk} gives a local argument independent of the ball theorem.

Figure~\ref{corrections} shows the size of the two corrections in the plane.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,
    edgegain/.style={draw=ink,line width=1.1pt},
    capgain/.style={draw=orange!76!black,dash pattern=on 4.3pt off 2pt,line width=1.1pt},
    gridline/.style={draw=black!18,line width=.34pt}]
\begin{scope}
\node[anchor=west] at (-.9,4.52) {\textbf{(a)}\enspace Grains per vertex};
\foreach \k in {3,4,...,10}{
 \pgfmathsetmacro{\h}{4*(10-\k)/7}
 \draw[gridline] (0,\h)--(6,\h);
 \node[anchor=east] at (0,\h) {$10^{-\k}$};}
\foreach \x/\lab in {0/0.55,1.5/0.65,3/0.75,4.5/0.85,6/0.95}{
 \draw (\x,0)--++(0,-.08) node[below] {$\lab$};}
\draw (0,4)--(0,0)--(6,0);
\draw[edgegain] plot coordinates {
(0.0000,3.42084) (0.0750,3.41192) (0.1500,3.40264) (0.2250,3.39301) (0.3000,3.38302)
(0.3750,3.37266) (0.4500,3.36192) (0.5250,3.35081) (0.6000,3.33932) (0.6750,3.32744)
(0.7500,3.31517) (0.8250,3.30250) (0.9000,3.28942) (0.9750,3.27593) (1.0500,3.26203)
(1.1250,3.24769) (1.2000,3.23291) (1.2750,3.21770) (1.3500,3.20202) (1.4250,3.18589)
(1.5000,3.16928) (1.5750,3.15219) (1.6500,3.13461) (1.7250,3.11652) (1.8000,3.09791)
(1.8750,3.07876) (1.9500,3.05908) (2.0250,3.03883) (2.1000,3.01802) (2.1750,2.99661)
(2.2500,2.97459) (2.3250,2.95195) (2.4000,2.93301) (2.4750,2.91577) (2.5500,2.89779)
(2.6250,2.87905) (2.7000,2.85954) (2.7750,2.83923) (2.8500,2.81809) (2.9250,2.79611)
(3.0000,2.77324) (3.0750,2.74947) (3.1500,2.72477) (3.2250,2.69908) (3.3000,2.67239)
(3.3750,2.64466) (3.4500,2.61583) (3.5250,2.58587) (3.6000,2.55474) (3.6750,2.52237)
(3.7500,2.48873) (3.8250,2.45374) (3.9000,2.41734) (3.9750,2.37947) (4.0500,2.34005)
(4.1250,2.29901) (4.2000,2.25624) (4.2750,2.21167) (4.3500,2.16518) (4.4250,2.11665)
(4.5000,2.06597) (4.5750,2.01300) (4.6500,1.95757) (4.7250,1.89953) (4.8000,1.83867)
(4.8750,1.77479) (4.9500,1.70766) (5.0250,1.63699) (5.1000,1.56248) (5.1750,1.48379)
(5.2500,1.40052) (5.3250,1.31220) (5.4000,1.21831) (5.4750,1.11820) (5.5500,1.01114)
(5.6250,0.89625) (5.7000,0.77244) (5.7750,0.63841) (5.8500,0.49254) (5.9250,0.33277)
(6.0000,0.15646)};
\draw[capgain] plot coordinates {
(0.0000,3.94010) (0.0750,3.93211) (0.1500,3.92385) (0.2250,3.91533) (0.3000,3.90655)
(0.3750,3.89751) (0.4500,3.88819) (0.5250,3.87860) (0.6000,3.86872) (0.6750,3.85857)
(0.7500,3.84812) (0.8250,3.83739) (0.9000,3.82635) (0.9750,3.81502) (1.0500,3.80337)
(1.1250,3.79141) (1.2000,3.77913) (1.2750,3.76652) (1.3500,3.75359) (1.4250,3.74033)
(1.5000,3.72672) (1.5750,3.71275) (1.6500,3.69842) (1.7250,3.68371) (1.8000,3.66863)
(1.8750,3.65315) (1.9500,3.63727) (2.0250,3.62098) (2.1000,3.60426) (2.1750,3.58712)
(2.2500,3.56952) (2.3250,3.55146) (2.4000,3.53742) (2.4750,3.52532) (2.5500,3.51267)
(2.6250,3.49946) (2.7000,3.48567) (2.7750,3.47128) (2.8500,3.45627) (2.9250,3.44063)
(3.0000,3.42433) (3.0750,3.40734) (3.1500,3.38966) (3.2250,3.37125) (3.3000,3.35208)
(3.3750,3.33213) (3.4500,3.31136) (3.5250,3.28975) (3.6000,3.26726) (3.6750,3.24384)
(3.7500,3.21946) (3.8250,3.19408) (3.9000,3.16765) (3.9750,3.14011) (4.0500,3.11141)
(4.1250,3.08149) (4.2000,3.05029) (4.2750,3.01773) (4.3500,2.98373) (4.4250,2.94820)
(4.5000,2.91106) (4.5750,2.87220) (4.6500,2.83150) (4.7250,2.78884) (4.8000,2.74407)
(4.8750,2.69703) (4.9500,2.64754) (5.0250,2.59540) (5.1000,2.54038) (5.1750,2.48222)
(5.2500,2.42062) (5.3250,2.35524) (5.4000,2.28566) (5.4750,2.21142) (5.5500,2.13197)
(5.6250,2.04662) (5.7000,1.95459) (5.7750,1.85489) (5.8500,1.74629) (5.9250,1.62726)
(6.0000,1.49581)};
\node at (3,-.82) {Opening probability $p$};
\end{scope}
\begin{scope}[xshift=8.05cm]
\node[anchor=west] at (-.8,4.52) {\textbf{(b)}\enspace Ratio to the leading term};
\foreach \y/\lab in {0/0,1/0.25,2/0.50,3/0.75,4/1}{
 \draw[gridline] (0,\y)--(6,\y);
 \node[anchor=east] at (0,\y) {$\lab$};}
\foreach \x/\lab in {0/0.55,2/0.70,4/0.85,6/1}{
 \draw (\x,0)--++(0,-.08) node[below] {$\lab$};}
\draw (0,4)--(0,0)--(6,0);
\draw[edgegain] plot coordinates {
(0.0000,0.02882) (0.0667,0.03041) (0.1333,0.03206) (0.2000,0.03379) (0.2667,0.03560)
(0.3333,0.03750) (0.4000,0.03948) (0.4667,0.04154) (0.5333,0.04370) (0.6000,0.04596)
(0.6667,0.04831) (0.7333,0.05077) (0.8000,0.05333) (0.8667,0.05600) (0.9333,0.05878)
(1.0000,0.06168) (1.0667,0.06471) (1.1333,0.06786) (1.2000,0.07114) (1.2667,0.07455)
(1.3333,0.07810) (1.4000,0.08180) (1.4667,0.08564) (1.5333,0.08964) (1.6000,0.09380)
(1.6667,0.09812) (1.7333,0.10260) (1.8000,0.10726) (1.8667,0.11210) (1.9333,0.11712)
(2.0000,0.12233) (2.0667,0.12774) (2.1333,0.13569) (2.2000,0.14548) (2.2667,0.15589)
(2.3333,0.16697) (2.4000,0.17875) (2.4667,0.19127) (2.5333,0.20457) (2.6000,0.21869)
(2.6667,0.23368) (2.7333,0.24959) (2.8000,0.26645) (2.8667,0.28433) (2.9333,0.30327)
(3.0000,0.32334) (3.0667,0.34458) (3.1333,0.36706) (3.2000,0.39085) (3.2667,0.41600)
(3.3333,0.44259) (3.4000,0.47069) (3.4667,0.50036) (3.5333,0.53170) (3.6000,0.56478)
(3.6667,0.59969) (3.7333,0.63650) (3.8000,0.67533) (3.8667,0.71625) (3.9333,0.75938)
(4.0000,0.80481) (4.0667,0.85265) (4.1333,0.90302) (4.2000,0.95603) (4.2667,1.01181)
(4.3333,1.07048) (4.4000,1.13219) (4.4667,1.19705) (4.5333,1.26524) (4.6000,1.33688)
(4.6667,1.41215) (4.7333,1.49121) (4.8000,1.57422) (4.8667,1.66138) (4.9333,1.75287)
(5.0000,1.84889) (5.0667,1.94964) (5.1333,2.05534) (5.2000,2.16621) (5.2667,2.28251)
(5.3333,2.40446) (5.4000,2.53234) (5.4667,2.66641) (5.5333,2.80698) (5.6000,2.95433)
(5.6667,3.10878) (5.7333,3.27068) (5.8000,3.44037) (5.8667,3.61822) (5.9333,3.80463)
(6,4)};
\draw[capgain] plot coordinates {
(0.0000,0.09460) (0.0667,0.09795) (0.1333,0.10140) (0.2000,0.10493) (0.2667,0.10856)
(0.3333,0.11228) (0.4000,0.11610) (0.4667,0.12002) (0.5333,0.12404) (0.6000,0.12816)
(0.6667,0.13239) (0.7333,0.13672) (0.8000,0.14117) (0.8667,0.14572) (0.9333,0.15038)
(1.0000,0.15516) (1.0667,0.16005) (1.1333,0.16506) (1.2000,0.17020) (1.2667,0.17547)
(1.3333,0.18086) (1.4000,0.18638) (1.4667,0.19203) (1.5333,0.19780) (1.6000,0.20371)
(1.6667,0.20976) (1.7333,0.21594) (1.8000,0.22225) (1.8667,0.22871) (1.9333,0.23532)
(2.0000,0.24206) (2.0667,0.24896) (2.1333,0.26067) (2.2000,0.27558) (2.2667,0.29123)
(2.3333,0.30766) (2.4000,0.32489) (2.4667,0.34298) (2.5333,0.36194) (2.6000,0.38182)
(2.6667,0.40265) (2.7333,0.42448) (2.8000,0.44734) (2.8667,0.47128) (2.9333,0.49633)
(3.0000,0.52255) (3.0667,0.54998) (3.1333,0.57867) (3.2000,0.60867) (3.2667,0.64003)
(3.3333,0.67280) (3.4000,0.70703) (3.4667,0.74279) (3.5333,0.78012) (3.6000,0.81910)
(3.6667,0.85978) (3.7333,0.90222) (3.8000,0.94649) (3.8667,0.99266) (3.9333,1.04080)
(4.0000,1.09097) (4.0667,1.14326) (4.1333,1.19774) (4.2000,1.25449) (4.2667,1.31358)
(4.3333,1.37510) (4.4000,1.43914) (4.4667,1.50578) (4.5333,1.57511) (4.6000,1.64724)
(4.6667,1.72224) (4.7333,1.80022) (4.8000,1.88128) (4.8667,1.96553) (4.9333,2.05307)
(5.0000,2.14401) (5.0667,2.23845) (5.1333,2.33653) (5.2000,2.43835) (5.2667,2.54404)
(5.3333,2.65372) (5.4000,2.76753) (5.4667,2.88558) (5.5333,3.00802) (5.6000,3.13498)
(5.6667,3.26661) (5.7333,3.40305) (5.8000,3.54446) (5.8667,3.69098) (5.9333,3.84277)
(6,4)};
\draw[fill=white,line width=.8pt] (6,4) circle (2pt);
\node at (3,-.82) {Opening probability $p$};
\end{scope}
\draw[edgegain] (.55,-1.47)--(1.38,-1.47) node[right,black] {Edge correction $\lambda_-^*-m$};
\draw[capgain] (7,-1.47)--(7.83,-1.47) node[right,black] {Capacity correction $2m-1-\lambda_+^*$};
\end{tikzpicture}
\caption{How much do the attachments add to the lower bound and subtract
from the upper bound in dimension two? Panel (a) evaluates the two
corrections in~\eqref{sharp} on a logarithmic scale. Panel (b) divides
the edge correction by $8q^8$ and the capacity correction by $4q^6$.
The open circle marks their common limiting ratio as $p$ tends to one.
Neither plot requires an estimate of $m$.}
\label{corrections}
\end{figure}

\paragraph{Which limit is being taken?}
We first let $n$ grow at fixed $p<1$. The attachments used here
disappear at $p=1$, where Pegden and Smart~\cite[Theorem~1.1]{PS}
proved weak-star convergence for the single-source pile. In both
experiments the initial pile is prescribed. Sampling a stationary
sandpile on the square lattice gives a mean height of $17/8$ when
heights start at zero~\cite[Corollary~2]{LP}. Caracciolo and
Sportiello~\cite{CS} recover this value by integrating the height
probabilities. The threshold for stabilization under random loading
is a separate quantity~\cite{FLW}. In~\eqref{scale} the only
randomness comes from the bonds.

\section{What the Last Topplings Determine}

For finite $U\subset V$, let $E(U)$ be the set of open edges with both
endpoints in $U$. Suppose all vertices in $U$ have toppled.
In a legal stabilization, list the vertices of $U$ in increasing order
of their last toppling times.
Write $b_U(x)$ for the number of neighbours of $x$ in $U$ that occur later.
Each of these neighbours sends $x$ a grain after $x$ has finished toppling.
It follows that
\begin{equation}\label{elementary}
 b_U(x)\le h_n(x)\le\deg(x)-1,\qquad
 \sum_{x\in U}b_U(x)=|E(U)|.
\end{equation}
Each edge is counted at its earlier endpoint. Le Borgne and
Rossin~\cite{LR} used the internal edge count on the square lattice.
Fey-den Boer and Redig~\cite[Lemma~4.11]{FR} derived bounds on the
mean height of the toppled set by burning, and Levine and
Peres~\cite[Sec.~4]{LP09} gave the last-toppling argument for subsets
of that set. Bou-Rabee~\cite{BR}
uses the same count on the percolation cluster. In a large cube
the two bounds give $m$ and $2m-1$ per cluster vertex. To improve
them we will compare the total height on a small subgraph with both
sides of~\eqref{elementary}.

The lower bound also proves termination on any infinite connected
locally finite graph. Apply it at the end of a finite legal prefix
to the entire set of vertices toppled so far, using their current
heights. This set is connected when nonempty, since a new vertex
other than $o$ must have received a grain from a previous toppling.
It has at most $n+1$ vertices by the edge count. An infinite sequence
would therefore topple some vertex infinitely often. Every neighbour
would then have to topple infinitely often too, since its height never
exceeds $n$. Connectedness gives a contradiction.

\paragraph{A single point of attachment.}
Let $H$ be a finite connected open subgraph of $V$ with a distinguished
vertex $r$, its root. Write $S=V(H)\setminus\{r\}$. Every open edge incident
to $S$ must belong to $H$, and we require $o\notin S$. Thus only $r$
can connect $H$ to the rest of $V$.

Suppose first that $V(H)\subset U$. The root must be first in the order
restricted to $H$. If $x\in S$ were
first, every neighbour of $x$ would topple later, contradicting stability.
Consequently the part of the edge count in~\eqref{elementary} assigned to
$S$ is exactly $|E(S)|$. All edges from $r$ to $S$ are charged to $r$.

\paragraph{Burning.}
The order of last topplings gives a necessary condition on the
heights that we can check without reconstructing the evolution. We use the
\emph{burning test} described by Dhar~\cite{DharReview}.
Remove $r$ first. Then remove any vertex whose height is at least
the number of its neighbours still present. Keep the heights fixed
throughout. They pass the test if some sequence of removals empties
$H$. When every vertex has toppled, the order of last topplings
is such a sequence by~\eqref{elementary}.

Even if part of $H$ never topples, conservation of grains imposes
a second constraint. Measure topplings relative to the root by
setting $w(x)=u_n(r)-u_n(x)$ on $H$, so $w(r)=0$.
Each $x\in S$ starts empty. Counting grains entering and leaving $x$ gives
\begin{equation}\label{lap}
 h_n(x)=\sum_{y\sim x}\big(u_n(y)-u_n(x)\big)
       =\sum_{y\sim x}\big(w(x)-w(y)\big)=:(Lw)(x).
\end{equation}
Here $y\sim x$ denotes an open edge. The operator $L$ is the graph
Laplacian with the root pinned to zero, in the positive sign convention.

Now treat $r$ as a sink. Two height vectors on $S$ are equivalent
when their difference is $Lv$ for an integer $v$ pinned at $r$.
Each class contains a unique recurrent representative~\cite[Theorem~2.11]{Jarai}.
A stable vector is recurrent precisely when every nonempty $T\subset S$
contains a vertex with at least as many grains as neighbours
in $T$~\cite[Lemma~4.2]{HLM}. The first vertex of $T$ removed by the
burning test has this property. Conversely, applying the condition to
the remaining vertices at each step gives a burning order
\cite[Section~4]{Jarai}. Since~\eqref{lap} puts $h_n$ in the zero
class on $S$, passing the test identifies it with the identity of
the sandpile group.
Dukes and Selig~\cite[Theorem~3.2]{DS} describe how recurrent states
decompose at a cut vertex. Here we also need a bound before all the
vertices have toppled.

To bound the mass we compare potentials. For a stabilizable pile on
$\Z^d$, least action says
that the legal odometer is the smallest nonnegative stabilizing
toppling count~\cite[Lemma~2.3]{FLP}. Here we compare the differences
$u_n(r)-u_n(x)$. The pointwise bound below is the zero-configuration
case of maximal action due to Alfaro, Valencia and
Vargas~\cite[Lemma~2.3 and Corollary~2.5]{AVV}. When we sum the Laplacian,
only edges at the root remain. This gives a bound on the total
mass off the root.

\begin{lemma}\label{burn}
Suppose $w,w'$ are integer valued on $H$, vanish at $r$, and give
stable nonnegative heights $Lw,Lw'$ on $S$. If $Lw'$ passes the
burning test, then $w\le w'$ and
$\sum_{x\in S}Lw(x)\le\sum_{x\in S}Lw'(x)$.
If both pass, then $w=w'$.
\end{lemma}
\begin{proof}
If $w-w'$ has a positive maximum, let $T$ be
the set on which it is attained. Then $T\subset S$. For $x\in T$, each
neighbour outside $T$ contributes at least one to $L(w-w')(x)$ by
integrality. Write $\deg_T(x)$ for the number of neighbours in $T$.
At the first $x\in T$ removed in a burning order for $Lw'$, we have
\[
 Lw'(x)\ge\deg_T(x),\qquad L(w-w')(x)\ge\deg(x)-\deg_T(x).
\]
Adding gives $Lw(x)\ge\deg(x)$, contradicting stability. Hence $w\le w'$.
All terms from edges internal to $S$ cancel in the sum of the Laplacian,
leaving only the edges at $r$. In particular,
\[
  \sum_{x\in S}Lw(x)=\sum_{\substack{x\in S\\x\sim r}}w(x)
  \ \le\ \sum_{\substack{x\in S\\x\sim r}}w'(x)=\sum_{x\in S}Lw'(x).
\]
If both height vectors pass, interchanging $w$ and $w'$ gives equality
of the potentials throughout $H$.
\end{proof}

\section{Squares and Ladders}

We now compute the mass off the root for each attachment.
The \emph{core} is either an open unit square or a full ladder of two rows
and four columns in a coordinate plane, with all rungs present. We also
allow a square with one leaf attached to the corner opposite $r$. Each
graph must satisfy the attachment condition of Section~2. Reflection
and rotation leave two choices of root on the ladder.

\begin{figure}[ht!]
\centering
\begin{tikzpicture}[x=1.03cm,y=1.03cm,
  bond/.style={line width=.85pt},
  site/.style={draw,circle,fill=white,minimum size=5.8mm,inner sep=0pt,font=\small},
  root/.style={site,fill=black,text=white},
  lab/.style={font=\small,anchor=north}]
\foreach \offset/\height in {0/0,3.0/2}{
 \begin{scope}[xshift=\offset cm]
 \draw[bond] (0,1) rectangle (1,0);
 \ifnum\height=2
  \draw[bond] (1,0)--(2,0);
  \node[site] at (2,0) {0};
  \node[lab] at (1,-.52) {Square with leaf};
 \else
  \node[lab] at (.5,-.52) {Square};
 \fi
 \node[root] at (0,1) {$r$};
 \node[site] at (1,1) {1};
 \node[site] at (0,0) {1};
 \node[site] at (1,0) {\height};
 \end{scope}}
\foreach \offset in {6.65,11.05}{
 \begin{scope}[xshift=\offset cm]
 \draw[bond] (0,1) rectangle (3,0) (1,0)--(1,1) (2,0)--(2,1);
 \end{scope}}
\begin{scope}[xshift=6.65cm]
 \node[root] at (0,1) {$r$};
 \foreach \x/\y/\h in {1/1/2,2/1/2,3/1/1,0/0/1,1/0/2,2/0/1,3/0/1}
  \node[site] at (\x,\y) {\h};
 \node[lab] at (1.5,-.52) {Corner root};
\end{scope}
\begin{scope}[xshift=11.05cm]
 \node[root] at (1,1) {$r$};
 \foreach \x/\y/\h in {0/1/1,2/1/1,3/1/1,0/0/1,1/0/2,2/0/2,3/0/0}
  \node[site] at (\x,\y) {\h};
 \node[lab] at (1.5,-.52) {Interior root};
\end{scope}
\end{tikzpicture}
\caption{Heights after every vertex in the drawing has toppled.
Only the black vertex has open bonds leading outside. Its height
is left unspecified.}
\label{graphs}
\end{figure}

On either square, name the three nonroots $a,b,c$ clockwise from $r$,
and call the leaf $\ell$ if present. Taking $w=(1,1,1)$ gives heights
$(1,0,1)$ on the bare square. We can remove $a,c,b$ in that order.
With the leaf, $w=(2,3,2,3)$ in the order $a,b,c,\ell$ gives $(1,2,1,0)$.
After $a$ burns, $b$ has two neighbours left, so $a,b,c,\ell$ works.
This second identity also follows from the even-cycle calculation in
Gao and Li~\cite[proof of Proposition~5.1]{GL}. The extra leaf stays
empty, yet it raises the height at $b$ by two. With one additional
internal edge this leaves a gain of one grain.

For the ladders, name the top row $a,b,c,d$ and the bottom row $e,f,g,h$
from left to right. The following entries are in their geometric positions.
The star marks the omitted root height.
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}l}
 r&w&Lw&\text{Order after }r\\[3pt]
 a&\begin{pmatrix}0&6&9&10\\4&7&9&10\end{pmatrix}
  &\begin{pmatrix}*&2&2&1\\1&2&1&1\end{pmatrix}&b,c,d,e,f,g,h\\[7pt]
 b&\begin{pmatrix}2&0&3&4\\3&3&4&4\end{pmatrix}
  &\begin{pmatrix}1&*&1&1\\1&2&2&0\end{pmatrix}&a,e,f,g,c,d,h
\end{array}
\]
For instance, in the second ladder $Lw(g)=3\cdot4-3-3-4=2$.
All the displayed heights are stable, and the orders verify burning.
Lemma~\ref{burn} therefore gives the heights in Figure~\ref{graphs}.

Let $M$ be the sum of the displayed heights off the root.
The stable capacity of these vertices is
$K=\sum_{x\in S}(\deg(x)-1)$. Once all vertices have toppled,
$M-|E(S)|$ is the excess over the edge count in~\eqref{elementary}.
For every $n$, at least $K-M$ units of stable capacity remain unused
by Lemma~\ref{burn}.

In the terminology of Kassel and Wilson~\cite[eq.~(11)]{KW},
the excess is the \emph{level} of this recurrent configuration. Indeed,
subtracting $|E(H)|-\deg_H(r)$ from its mass subtracts exactly
$|E(S)|$. Merino
L\'opez's formula~\cite{Merino} counts all recurrent configurations by
level, as recalled in~\cite[Theorem~6]{LP}. Here the zero class picks
out just one of them. Summing the degrees on $S$ gives a check
on the excess and deficit in the table,
\[
 (M-|E(S)|)+(K-M)=K-|E(S)|=|E(H)|-|V(H)|+1 .
\]
This is the number of independent cycles of the attachment. The excess
and deficit therefore sum to one on either square and to three on either
ladder.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Attachment & $|E(S)|$ & $M$ & $K$ & Excess & Deficit\\
\midrule
Square & 2&2&3&0&1\\
Square with leaf & 3&4&4&1&0\\
Ladder, corner root & 8&10&11&2&1\\
Ladder, interior root & 7&8&10&1&2\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Why the gains add.}
Each core has a cycle through all its vertices and hence stays connected
on deletion of any one vertex. A leaf has degree one and cannot belong
to a core. Suppose a second core meets a nonroot of the first core.
To reach a vertex outside the first attachment it would have to pass
through the first root. Deleting that root would then disconnect the
second core. Thus the second core lies in the first. Choose a vertex of the
second core different from both roots. It is a nonroot in the second
core met by the first. Reversing the argument gives the other inclusion.

On a fixed qualifying core the root is the unique vertex that can start
an infinite simple open path avoiding the rest of the core. Indeed,
the root has such a path since it belongs to $V$, while the only possible
exit at a nonroot ends at a leaf. Once the root is fixed, the open bonds
at the other vertices determine the decoration. Finally a shared leaf
forces a shared nonroot neighbour. Thus distinct attachments can share
only roots, whose heights are excluded from both gains. In particular
their open edge sets are disjoint.

\section{How Often the Attachments Occur}

How many attachments of each type should we expect per lattice
site? At this stage we count only the geometry and the connection
to infinity. We average over all lattice sites, before conditioning
on membership in $V$. Neither the position of the source nor the
history of topplings enters this count.

Anchor each core at its coordinatewise minimum. An unordered pair
of axes determines a square. For a ladder we also specify the long
axis. This lists each translated core once. We sum over all possible
roots, including the four choices in each symmetry class on the ladder.

\paragraph{The bond count.}
Let $s=|S|$, let $e$ count all edges of $H$, and let $t$ be the degree
of $r$ within $H$. There are $2ds$ lattice bond ends at the nonroots.
The required open bonds use $2e-t$ of them. Every other bond touching $S$
must be closed. Since the drawings contain every lattice adjacency between
their vertices, these remaining bonds are all distinct. Their number is
\begin{equation}\label{close}
  2ds-2e+t=
  \begin{cases}
     6d-6 &\text{for a square},\\
     8d-8 &\text{for a square with leaf},\\
     14d-20+t &\text{for a ladder, with }t=2\text{ or }3 .
  \end{cases}
\end{equation}

\paragraph{An exit to infinity.}
Fix a square or ladder $Q$ and write $N=|Q|$. When a vertex of $Q$
lies in $V$, an infinite simple open path from it has a last visit
to $Q$. This observation gives an exit with probability at least
$\theta$. The estimate misses configurations in which the chosen
vertex is isolated but another vertex of $Q$ has an exit.
The following lemma counts some of these configurations.

\begin{lemma}\label{exit}
For each $r\in Q$ let $F_r$ be an event determined by bonds that do
not touch $Q\setminus\{r\}$. Suppose $E=\bigcup_{r\in Q}F_r$ contains
$\{x\in V\}$ for every $x\in Q$. Then
\[
  \sum_{r\in Q}\PP(F_r)\ \ge\ \PP(E)\ \ge\ \theta g_N .
\]
\end{lemma}
\begin{proof}
Put $E_{-x}=\bigcup_{r\ne x}F_r$. It is independent of the event that
all $2d$ bonds at $x$ are closed. If both events occur, then $E$ holds
and $x\notin V$. Thus
\[
  \PP(E)-\theta\ \ge\ q^{2d}\PP(E_{-x}).
\]
On $E$ at least $N-1$ of the events $E_{-x}$ hold. Summing over $x$
gives $N(\PP(E)-\theta)\ge (N-1)q^{2d}\PP(E)$, as required.
\end{proof}

Take $F_r$ to be the event that an infinite simple open path starts at
$r$ and thereafter avoids $Q$. The last visit gives the covering
assumption of Lemma~\ref{exit}. Moreover $F_r$ uses no bond that we
prescribe for a bare square or ladder rooted at $r$. Write $P_r$ for
the probability of that rooted attachment. By independence and
\eqref{close}, on a square $P_r=p^4q^{6d-6}\PP(F_r)$, giving intensity
at least $\theta g_4 A$ over the $\binom d2$ coordinate planes.

On a ladder, each of the ten internal bonds must be open. Writing
$I$ for the four interior roots and $J_0$ for the four corner roots,
we obtain
\[
 P_r=p^{10}q^{14d-17}\PP(F_r)
 \begin{cases}
  1/q & r\in J_0,\\
  1   & r\in I.
 \end{cases}
\]
The deficit is one for a corner root and two for an interior root. Therefore
\[
 \sum_{r\in J_0}P_r+2\sum_{r\in I}P_r
 \ \ge\ a p^{10}q^{14d-17}\sum_{r\in Q}\PP(F_r)
 \ \ge\ a p^{10}q^{14d-17}\theta g_8 .
\]
There are two choices of long axis per coordinate plane. Summing over
these orientations gives a deficit per site of at least $\theta a g_8 C$.
For the excess, counting only one grain per ladder gives at least
$\theta g_8 C$ per site.

\paragraph{Reserving a site for the leaf.}
For a square $Q$ assign to each corner $x$ a lattice neighbour $f(x)$
outside $Q$. The four sites are distinct since no exterior site neighbours
two corners. Let $G_r$ be the event that an infinite simple open path
starts at either $r$ or $f(r)$ and thereafter avoids $Q\cup f(Q)$.
The last visit to this enlarged set belongs to some pair $\{r,f(r)\}$.
For $x\ne r$ in $Q$, the event $G_r$ still inspects no bond at $x$.
Thus Lemma~\ref{exit} gives $\sum_{r\in Q}\PP(G_r)\ge\theta g_4$.
Require the extra bond $rf(r)$ to be open. Either starting point then
gives an escape from $r$.

If $x$ is opposite $r$, attach the leaf at $f(x)$. Open the five edges of
this graph and close the $8d-8$ other bonds at its nonroots. The event
$G_r$ uses none of these bonds and does not inspect $rf(r)$, since both
ends of this last bond lie in the enlarged set and a path in $G_r$
leaves it immediately. Hence the sum over roots is at least
$\theta g_4 p^6q^{8d-8}$ for this assignment.
At each corner list its $2d-2$ exterior neighbours and let the $j$th
assignment choose the $j$th neighbour at all four corners. For a fixed
root these choices give distinct, mutually exclusive leaf positions.
Summing over assignments and planes gives the intensity bound
\[
  \binom d2(2d-2)\,\theta g_4\,
  \underbrace{p}_{\text{escape bond}}\,
  \underbrace{p^5 q^{8d-8}}_{\text{square and leaf}}
  =\theta g_4 B.
\]
Only this lower bound uses the extra escape bond. In the actual count
we include every square with the required leaf and an exit to infinity
through its root, whatever the first step of that exit.

\paragraph{Connecting every possible root to the exterior.}
The last-visit argument gives at least one exit among all the roots.
When $p$ is close to one, we can afford to open a few more bonds and
obtain a bound for each root separately.

Fix the rooted shape $H$, including the position of the leaf if present.
Let $B_0$ be its smallest axis-parallel lattice box, with side lengths
$b_i$ counted in sites. Enlarge each interval by one step at both ends
to obtain $B_1$ with boundary $\Sigma=B_1\setminus B_0$. Let $W$ be
the event that some $x\in\Sigma$ starts an infinite simple open path
whose subsequent vertices all lie outside $B_1$. The set of such exits
is determined by bonds with at least one endpoint outside $B_1$.

An infinite simple open path from $r$ has a last visit to $B_1$, so
$\{r\in V\}$ implies $W$ and the opening of at least one bond at $r$.
Every bond at $r$ lies inside $B_1$, whence
\[
  \theta\le (1-q^{2d})\PP(W).
\]
Given the exterior bonds, it suffices to open a path from $r$ to
one of the exits. We take its first step onto $\Sigma$ and stay there.
These bonds are independent of every prescription at the nonroots,
including the closures in~\eqref{close}. To control the cost of a long
path, we pair each boundary site with its reflection.

Fix a neighbour $y$ of $r$ on $\Sigma$. There is always one, since a
leaf extends the box away from the root and on a ladder one may step
out across a long side. Translate $B_1$ to $\prod_i[0,w_i]\cap\Z^d$
with $w_i=b_i+1$, and write $x^*=w-x$ for central reflection.
Let $L(x)$ be one plus the distance from $y$ to $x$ along lattice bonds
of $\Sigma$. Then
\[
 L(x)+L(x^*)\le 2+\sum_i w_i.
\]
Indeed, take a boundary coordinate $i$ of $y$. If $x$ has a boundary
coordinate $j\ne i$, we can reach either target by first adjusting
coordinate $j$ on the starting face and then finishing on the target
face. The two paths together use at most $w_k$ steps in coordinate $k$
since $|y_k-x_k|+|y_k-x_k^*|\le w_k$. Otherwise, after interchanging
the targets if needed, $x_i=y_i$ and $x^*$ lies on the opposite face.
Reach $x$ directly on the starting face. For $x^*$ go via the nearer
of the two routes through an endpoint of another coordinate $j\ne i$.
The combined cost in this coordinate is exactly
\[
 |y_j-x_j|+\min\{y_j+x_j^*,\,2w_j-y_j-x_j^*\}=w_j.
\]
All other coordinates cost at most their widths as before.

On $W$ let $X$ and $Y$ be the first and last eligible exit sites
in lexicographic order.
Reflection preserves the exterior bond law and reverses the order,
so $Y$ has the conditional law of $X^*$. The reflected site $X^*$
need not be an exit in the given configuration. Choose a shortest
route via $y$ to each of $X$ and $Y$. Opening either one suffices,
even if the routes share bonds. Given the exterior bonds, the
probability of success is at least the larger of the two route
probabilities and hence at least their average. Taking expectations
and using reflection gives the following bound on the probability
$\pi_r$ of an infinite open path from $r$ avoiding $S$,
\[
 \pi_r\ge \PP(W)\,\EE\left[
   \frac{p^{L(X)}+p^{L(X^*)}}2\,\middle|\,W\right]
 \ge \PP(W)\,p^{1+\frac12\sum_i w_i}.
\]
The last step uses the arithmetic--geometric mean inequality. The
exponent is $d+2$ on the square, $d+5/2$ with a leaf, and $d+3$ on
the ladder. We round the middle exponent up to $d+3$.

With $T=d+3$ and $\beta=p^T/(1-q^{2d})$ this gives
\[
 \PP(\text{rooted attachment})=p^e q^{2ds-2e+t}\pi_r,\qquad
 \pi_r\ge\theta\beta
 \begin{cases}
  p^{-1} &\text{for a bare square},\\
  1      &\text{otherwise}.
 \end{cases}
\]
There are four roots per square. Summing gives $4\theta\beta A/p$
for the bare square and $4\theta\beta B/p$ for the decorated
square, since $B$ includes an extra escape bond.
The ladder has four roots of each type. Relative to the common factor
$p^{10}q^{14d-17}$, each corner costs a factor $1/q$ and contributes
two grains of excess and one of deficit. Each interior root contributes
one of excess and two of deficit. Summing over orientations, the
respective lower bounds on the excess and deficit per site are
\[
 4(1+2/q)\theta\beta C,\qquad
 4(2+1/q)\theta\beta C.
\]
For each count we take the larger of the two lower bounds obtained
in this section. The two squares give the same multiplier $\alpha$
in~\eqref{sharp}.

\section{From the Local Counts to the Density}\label{bulk}

The two estimates make different demands on the pile. To count
unused capacity we need only stability and a source outside the
attachments. To count the excess over the internal edges we used
the last toppling of each vertex. We therefore keep track of how
many vertices in the observation cube have never toppled.

\begin{claim}\label{local}
Almost surely every subsequential weak limit $\mu$ of $\mu_n$ has a
density $f$ satisfying $f\le\theta\lambda_+^*$ almost everywhere.
For each closed axis-parallel cube $J$ of positive volume with rational
vertices and $0\notin J$, put
\[
 T_n(J)=\#\{x\in V\cap(o+RJ):u_n(x)=0\}.
\]
Along the same subsequence,
\[
 \frac{\mu(J)}{|J|}+d\liminf_n\frac{T_n(J)}{n|J|}
 \ \ge\ \theta\lambda_-^* .
\]
In particular, if the lower limit vanishes for every such $J$ in an
open set $O$, then $f\ge\theta\lambda_-^*$ almost everywhere in $O$.
\end{claim}

\begin{proof}
Fix a closed rational cube $J$ of positive volume away from zero.
Put $U_n=V\cap(o+RJ)$ and $v_n=n|J|$. Let $N_A,N_B$ count the bare
squares and squares with a leaf wholly contained in $U_n$. Write
$N_c,N_i$ for the numbers of complete ladders with corner and interior
roots. All counts refer to attachments as in Section~4. We have
\begin{align}
 \sum_{x\in U_n} h_n(x)
 &\le \sum_{x\in U_n}(\deg(x)-1)-N_A-N_c-2N_i,\label{upper}\\
 \sum_{x\in U_n} h_n(x)
 &\ge |E(U_n)|+N_B+2N_c+N_i-d\,T_n(J).\label{lower}
\end{align}
For~\eqref{upper}, the source lies outside $U_n$, so we may use the
total mass bound of Lemma~\ref{burn} on each attachment and add the
deficits. For~\eqref{lower}, let $Z$ be the set of vertices in $U_n$
that have never toppled. On $U_n\setminus Z$ use~\eqref{elementary}
with the excess of every attachment contained there. Each vertex of
$Z$ retains at least one grain from each neighbour in $U_n\setminus Z$.
Thus the only edges lost are those in $E(Z)$.

The error term in~\eqref{lower} must also cover the excess of
each attachment that meets $Z$. After paying for the missing edges,
we have
\[
 d|Z|-|E(Z)|=\sum_{x\in Z}\left(d-\tfrac12\deg_Z(x)\right).
\]
Consider a contributing attachment that meets $Z$. If $r\in Z$ then
all of $S$ lies in $Z$, since no grain could enter through $r$.
Each attachment with positive excess has at least four nonroots of
degree at most three. Their terms in the sum give at least two units.
If $r\notin Z$, put $A_0=S\cap Z\ne\varnothing$. Every neighbour in
$Z$ of a site in $A_0$ lies in $A_0$. These sites contribute
$d|A_0|-|E(A_0)|\ge d$, since along every coordinate axis the finite
set has at least two missing bond ends. In either case the nonroots
cover the full loss, at most two grains. The nonroot sets are disjoint.
This proves~\eqref{lower}.

Apply the spatial ergodic theorem for the independent bond field to
cluster membership, degree on the cluster and the attachment counts
at a site. Each is a bounded function of the translated environment,
even when it involves a path to infinity. The bond field is ergodic
under translations, and the lattice boxes $F_n=(RJ)\cap\Z^d$ form
a tempered F{\o}lner sequence as in~\cite{Lin}. Indeed a fixed translation
changes $O(R^{d-1})$ sites, while $\bigcup_{k<n}(F_n-F_k)$ lies in a box
of side $O_J(R)$ and $|F_n|\sim n|J|$.
Translating by the fixed source, requiring entire attachments to lie in
the cube and replacing the half-sum of degrees by the internal edge count
each cost $O(R^{d-1})$ in the sums. Thus
\[
 \frac{|E(U_n)|}{v_n}\longrightarrow\theta m,\qquad
 \frac1{v_n}\sum_{x\in U_n}(\deg(x)-1)\longrightarrow\theta(2m-1).
\]
The attachment counts divided by $v_n$ converge to the intensities
estimated in Section~4. These statements hold simultaneously for
all rational cubes and all fixed lattice translates.

Stability bounds $\mu_n$ by $(2d-1)/n$ times the counting measure on
the rescaled lattice. Testing against nonnegative continuous functions
of compact support and taking Riemann sums shows that every limit has
a density $f\le 2d-1$. In particular $\mu(\partial J)=0$ and along the
subsequence
\[
  \frac1{v_n}\sum_{x\in U_n}h_n(x)
  \longrightarrow \frac{\mu(J)}{|J|}.
\]
Divide~\eqref{upper} by $v_n$ and pass to the limit to bound this
average above by $\theta\lambda_+^*$. Move $dT_n(J)$ to the left
in~\eqref{lower}, divide by $v_n$ and take a lower limit. This gives
the asserted cube inequality. Differentiation along shrinking dyadic
cubes gives the pointwise statements almost everywhere.
\end{proof}

This is where we use the interior toppling conclusion of
Bou-Rabee's theorem~\cite{BR}. Take $O=D$ in Proposition~\ref{local}.
For each such cube inside the ball, $T_n(J)=0$ eventually.
By~\eqref{scale} the density in the ball is $\rho$. Division by
$\theta>0$ proves the bounds on $\lambda$ in Proposition~\ref{main}.

\section{Eliminating the Mean Degree}

\paragraph{How many first steps lead to infinity?}
Conditioning on membership in the infinite cluster biases the
degree at the origin. To compute this bias, expose every bond except
those at zero. Suppose $k$ neighbours reach
infinity without zero. For $0\in V$ we need $k\ge1$ and at least one of
the corresponding $k$ bonds open. Conditional on the exposure and this
event, the other $2d-k$ bonds retain their original law. The mean degree is
\[
 (2d-k)p+\frac{kp}{1-q^k}=2dp+\frac{kpq^k}{1-q^k}.
\]
The correction decreases with $k$ since $(q^{-k}-1)/k$ is an increasing
secant slope of the convex function $q^{-x}$. The endpoints $2d$ and $1$
give $dp/(1-q^{2d})\le m\le dp+q/2$ after averaging and halving.

For a neighbour $y$ let $A_y$ be the event that the bond $0y$ is
open and $y$ reaches infinity without zero. Write $J$ for the number
of these events that occur. Given the exposure, $J$ is binomial with
parameters $k,p$ and $\{0\in V\}=\{J\ge1\}$. In the preceding formula
the correction $kpq^k/(1-q^k)$ is $q$ times the conditional probability
that $J=1$ given the exposure and $J\ge1$. Consequently
\begin{equation}\label{one}
 2m-2dp=q\,u,\qquad u=\PP(J=1\mid 0\in V).
\end{equation}

On $A_y$, an open path from $0$ to $y$ avoiding the bond $0y$ gives
a second possible first step. Indeed one can follow this path and
then an infinite ray from $y$ avoiding zero, erasing loops.
For each of the $2d-2$ unit coordinate vectors $z$ of either sign
perpendicular to $y$, consider the path $(0,z,y+z,y)$. Fix one such
$z$ and add the path
\[
 (0,-y,-y+z,-y+2z,2z,y+2z,2y+2z,2y+z,2y,y).
\]
Figure~\ref{detours} shows all three paths when $d=2$.
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1.16cm,y=.94cm,font=\small,
    direct/.style={dashed,draw=black!60,line width=.8pt},
    quick/.style={draw=ink,line width=1.25pt},
    longpath/.style={draw=orange!76!black,line width=1.25pt}]
\foreach \shift in {0,7.3}{
 \begin{scope}[xshift=\shift cm]
 \foreach \i in {-1,0,1,2}{
  \draw[black!14] (\i,-1)--(\i,2) (-1,\i)--(2,\i);}
 \draw[direct] (0,0)--(1,0);
 \draw[quick] (0,0)--(0,1)--(1,1)--(1,0);
 \draw[quick] (0,0)--(0,-1)--(1,-1)--(1,0);
 \ifdim\shift pt>0pt
   \draw[longpath] (0,0)--(-1,0)--(-1,1)--(-1,2)--(0,2)--(1,2)--(2,2)--(2,1)--(2,0)--(1,0);
   \node at (.5,-1.62) {\textbf{(b)}\enspace A third path of length nine};
 \else
   \node at (.5,-1.62) {\textbf{(a)}\enspace Two paths of length three};
 \fi
 \foreach \i in {-1,0,1,2}{\foreach \j in {-1,0,1,2}{
  \fill (\i,\j) circle (1.35pt);}}
 \foreach \i/\name in {0/0,1/y}{
  \node[draw,circle,fill=white,inner sep=1pt,minimum size=5.1mm] at (\i,0) {$\name$};}
 \node[left] at (0,1) {$z$};
 \end{scope}}
\end{tikzpicture}
\caption{Detours around the dashed bond $0y$ in the plane.
The three paths in (b) share their endpoints but no bond. Thus the
probability that each path has a closed bond is $(1-p^3)^2(1-p^9)$.
In higher dimensions each additional coordinate direction supplies
two more three-step paths.}
\label{detours}
\end{figure}
The paths are pairwise edge-disjoint. The probability that each
contains a closed bond is therefore $s_p$. Fix all bonds outside the
paths. On the remaining finite set of bonds, failure of all the detours
is a decreasing event of probability $s_p$, while $A_y$ is increasing.
The unexposed bonds still have a product law. Harris's
inequality~\cite{Harris} applies to $A_y$ and the complement of the
failure event~\cite[Theorem~4.11]{Grimmett}. The conditional probability
that $A_y$ occurs and all detours fail is therefore at most $s_p$
times the conditional probability of $A_y$. Averaging over
the exterior bonds gives
$\PP(A_y,J=1)\le s_p\PP(A_y)$. Summing over $y$ and dividing by $\theta$
gives
\[
 u\le s_p\,\EE[J\mid J\ge1]\le s_p\big(u+2d(1-u)\big).
\]
Solving for $u$ in~\eqref{one} proves the upper bound in~\eqref{degree}.

\paragraph{Finite clusters near full occupancy.}
Only the singleton and the two-site cluster are needed for the
expansion~\eqref{expansion}. We give the boundary count that controls
all larger clusters, including ones of arbitrarily large diameter.

Let $K$ be a finite connected set containing zero. Fill the finite
components of its complement to form $\widehat K$, using lattice
adjacency irrespective of bond states. There is only one infinite
component of the complement since the exterior of a large lattice box
is connected for $d\ge2$. Each filled component neighbours $K$. Thus
both $\widehat K$ and its complement are connected. Write $\Pi$ for
the lattice bonds between them. The inner endpoint of each such bond
lies in $K$, so if $K$ is the open cluster of zero, all of $\Pi$ is
closed.

Call two bonds adjacent if they lie in a common unit square.
Then $\Pi$ is connected. In the dual lattice this is the connectivity
of the exterior plaquettes in Grimmett, Holroyd and
Kozma~\cite[Lemma~3.1]{GHK}. We give the argument in terms of bonds.

Each square contains an
even number of boundary bonds, all in the same adjacency component
if any occur. Consequently each component of $\Pi$ has even intersection
with every closed lattice walk, counting multiplicities. To see this,
commute consecutive perpendicular steps, which changes the walk by a
unit square, then cancel opposite steps within each coordinate direction.
If two boundary bonds belonged to different components, we could join
their inner endpoints in $\widehat K$ and their outer endpoints in
its complement. The resulting walk crosses each of those two components
just once.

If $|\Pi|=k$, the first boundary bond along the positive first axis
has at most $k$ possible positions. Every preceding site on the axis
lies on a different line parallel to the second axis, with at least
two boundary bonds on each such line. Starting at this first bond, a
walk of length $2k-2$ through the adjacency graph can visit all of
$\Pi$ by traversing a spanning tree twice. There are at most
\[
 k[6(d-1)]^{2k-2}
\]
possible boundaries, since each bond belongs to $2(d-1)$ unit squares.
In particular, for fixed $h$ the probability of a closed boundary of
size at least $h$ around zero is $O_{d,h}(q^h)$ as $q\downarrow0$, by
summing the count times $q^k$.

When $|K|\ge3$, it contains a connected triple. A straight triple
meets $1+3(d-1)$ coordinate lines and a bent triple meets
$2+2+3(d-2)$, both $3d-2$. Each line supplies at least two boundary
bonds. Thus the probability that the open cluster of zero is finite
and has at least three sites is $O_d(q^{6d-4})$. A singleton has
probability $q^{2d}$, and a specified neighbouring pair needs one open
bond and $4d-2$ closures. Since the origin has degree zero or one in
these two cases, respectively,
\[
\begin{aligned}
 \theta &= 1-q^{2d}-2dp\,q^{4d-2}+O_d(q^{6d-4}),\\
 \theta m&=dp-dp\,q^{4d-2}+O_d(q^{6d-4}).
\end{aligned}
\]
Dividing gives
\[
 m=dp+dp\,q^{2d}+dp(2dp-1+q^2)q^{4d-2}+O_d(q^{6d-4}).
\]
The $q^2$ in the parentheses comes from the square of the isolation
probability in $1/\theta$. Since $2dp-1+q^2=p(2d-1-q)$ this proves
\eqref{expansion}.

\paragraph{The probability of escape at a specified root.}
The same boundary count gives the first correction to $\pi_r$ for
each attachment. Recall that $t$ is the degree of $r$ within $H$.
We claim that
\begin{equation}\label{rootexpansion}
 \pi_r=1-q^{2d-t}+O_d(q^{2d-1}).
\end{equation}
Delete $S$ from the lattice and consider the open component $K$ of
$r$ in the remaining graph. Its probability of being a singleton is
exactly $q^{2d-t}$. If it is finite and larger, take a neighbour
$v\in K$ of $r$. Each of the $2d-1$ signed coordinate rays from $v$
other than the one towards $r$ avoids $S$. Indeed, if $v$ is outside
$B_0$ all these rays remain outside. The only other case is a leaf
transverse to the square, with $v$ one step from $r$ in that transverse
direction. The core is then in the layer behind $v$, and the leaf
differs from $v$ in two coordinates.

Form $\widehat K$ and $\Pi$ in the full lattice as above, with the
origin translated to $r$. Each of those rays crosses $\Pi$ on a
distinct bond disjoint from $S$. All boundary bonds avoiding $S$ must
be closed. Thus for a fixed boundary of size $k$ that can occur here
at least $\max\{2d-1,k-2d|S|\}$ specified bonds are closed. Summing
the preceding count with $q^{\max\{2d-1,k-2d|S|\}}$ in place of $q^k$
gives $O_d(q^{2d-1})$, since $|S|\le7$. This proves
\eqref{rootexpansion}.

In particular the square deficit and decorated-square excess per
cluster vertex are asymptotic to $4A$ and $4B$. The ladder excess and
deficit are asymptotic to $8C/q$ and $4C/q$, respectively, since corner
roots dominate. Thus~\eqref{sharp} captures the leading contributions
of these shapes. The remaining part of the cluster can contribute to
both gaps between $\lambda$ and the elementary bounds.

\paragraph{A lower bound from cycles.}
Let $W$ be a lattice box and $U=W+\{-1,0,1\}^d$.
For $x\in W$ and $j>1$, count the square based at $x$ with sides
$e_1,e_j$ if all four bonds are open and the square belongs to $V$.
Delete its $j$-bond at $x+e_1$. These bonds are distinct.

Every nonempty $S\subseteq W\cap V$ has an open bond leaving it.
Among these crossings choose $\{y,z\}$ minimizing $\min(y_1,z_1)$.
If it had been deleted, one of the other three sides of its square
would cross the cut with a smaller minimum. Thus a crossing remains. Starting with $S=W\cap V$, remove the inside
endpoint of a surviving crossing and repeat. This gives $|W\cap V|$
distinct surviving bonds in $U$.
Adding back the deleted bonds, we have at most half the sum of open
degrees in $U\cap V$.

A square with all four bonds open belongs to $V$ precisely when some $F_r$ of Section~4
occurs. Their union uses none of the four bonds. By Lemma~\ref{exit},
the probability of counting a given square is at least $p^4\theta g_4$.
Taking expectations gives
$|W|\theta[1+(d-1)p^4g_4]\le |U|\theta m$.
Letting the side length tend to infinity proves~\eqref{degree}.

\paragraph{Which density is bounded?}
A bare square illustrates why it matters which quantity we average.
For the single-source pile the three nonroot heights are
$(1,0,1)$ after all four vertices have toppled. For the least integer
superharmonic extension with a prescribed integer value at $r$, the
minimum principle forces every value to be at least that boundary
value, and the constant extension attains it. Its negative Laplacian
is therefore zero throughout $S$. The bounds on $\lambda$ concern
the grain heights of the single-source pile. Transferring them to the
charges of a least superharmonic extension would require a separate
argument.

\paragraph{Lean verification.}
The theorem \texttt{density\_theorem} in \texttt{DensityFinal}
proves~\eqref{sharp} and the strict inequalities above for
$d\ge2$ and $p_c(d)<p<1$. It uses the probability space and ball
theorem of~\cite{BR}. The finite proof follows the legal firing list
on each attachment. The disjointness argument lets us add the gains,
with a charge of at most $d$ per untoppled vertex. In a box strictly
inside the limiting ball and away from the source, this charge
eventually vanishes. The grain, edge and attachment counts all refer
to that same box.

The degree bounds and the expansion follow from the Bernoulli bond
law. For Proposition~\ref{local}, \texttt{FreeLocal} starts with an
arbitrary weakly convergent subsequence. Stability gives absolute
continuity. The count estimate passes to boxes off the origin, and
differentiation gives the bounds on the density. This proof uses no
ball theorem.

\paragraph{Acknowledgements.}
AI systems were used to develop the arguments, check the finite
examples and write the manuscript.


\begin{thebibliography}{99}
\small
\bibitem{BK}
R.~M. Burton and M.~Keane,
\href{https://doi.org/10.1007/BF01217735}{Density and uniqueness in percolation},
\emph{Commun. Math. Phys.} \textbf{121} (1989), 501--505.
\bibitem{Grimmett}
G.~R. Grimmett,
\href{https://www.statslab.cam.ac.uk/~grg1000/books/pgs-rev3.pdf}{\emph{Probability on Graphs: Random Processes on Graphs and Lattices}},
author's revision of 5 July 2012, Theorems~4.11 and~5.22.
\bibitem{Dhar}
D.~Dhar,
\href{https://doi.org/10.1103/PhysRevLett.64.1613}{Self-organized critical state of sandpile automaton models},
\emph{Phys. Rev. Lett.} \textbf{64} (1990), 1613--1616.
\bibitem{BCD}
A.~Bou-Rabee, W.~Cooperman and P.~Dario,
\href{https://doi.org/10.1090/tran/9264}{Rigidity of harmonic functions on the supercritical percolation cluster},
\emph{Trans. Amer. Math. Soc.} \textbf{378} (2025), 3823--3896.
\bibitem{BR}
A.~Bou-Rabee, \emph{The sandpile on the supercritical percolation cluster}.
Manuscript, revision \texttt{bdd562e}.
\href{https://github.com/nitromannitol/Sandpile-Percolation-Ball/blob/bdd562e88db5bf18f57a774aa02834962936cec7/paper/sections/intro.tex\#L9-L25}{Theorem 1.1(a)}
and \href{https://github.com/nitromannitol/Sandpile-Percolation-Ball/blob/bdd562e88db5bf18f57a774aa02834962936cec7/paper/sections/sandpile.tex\#L1-L39}{sandpile comparison}.
\bibitem{PS}
W.~Pegden and C.~K. Smart,
\href{https://doi.org/10.1215/00127094-2079677}{Convergence of the Abelian sandpile},
\emph{Duke Math. J.} \textbf{162} (2013), 627--642.
\bibitem{LP}
L.~Levine and Y.~Peres,
\href{https://arxiv.org/pdf/1106.2226v3}{The looping constant of $\Z^d$},
arXiv:1106.2226v3 (2012).
\bibitem{CS}
S.~Caracciolo and A.~Sportiello,
\href{https://doi.org/10.1088/1742-5468/2012/09/P09013}{Exact integration of height probabilities in the Abelian Sandpile Model},
\emph{J. Stat. Mech. Theory Exp.} (2012), P09013.
\bibitem{FLW}
A.~Fey, L.~Levine and D.~B. Wilson,
\href{https://doi.org/10.1103/PhysRevE.82.031121}{Approach to criticality in sandpiles},
\emph{Phys. Rev. E} \textbf{82} (2010), 031121.
\bibitem{LR}
Y.~Le Borgne and D.~Rossin,
\href{https://doi.org/10.1016/S0012-365X(02)00347-3}{On the identity of the sandpile group},
\emph{Discrete Math.} \textbf{256} (2002), 775--790.
\bibitem{FR}
A.~Fey-den Boer and F.~Redig,
\href{https://doi.org/10.1007/s10955-007-9450-6}{Limiting shapes for deterministic centrally seeded growth models},
\emph{J. Stat. Phys.} \textbf{130} (2008), 579--597.
\bibitem{LP09}
L.~Levine and Y.~Peres,
\href{https://doi.org/10.1007/s11118-008-9104-6}{Strong spherical asymptotics for rotor-router aggregation and the divisible sandpile},
\emph{Potential Anal.} \textbf{30} (2009), 1--27.
\bibitem{DharReview}
D.~Dhar,
\href{https://doi.org/10.1016/j.physa.2006.04.004}{Theoretical studies of self-organized criticality},
\emph{Physica A} \textbf{369} (2006), 29--70.
\bibitem{Jarai}
A.~A. J\'arai,
\href{https://arxiv.org/pdf/1401.0354v3}{Sandpile models},
arXiv:1401.0354v3 (2018).
\bibitem{HLM}
A.~E. Holroyd, L.~Levine, K.~M\'esz\'aros, Y.~Peres, J.~Propp and D.~B. Wilson,
\href{https://doi.org/10.1007/978-3-7643-8786-0_17}{Chip-firing and rotor-routing on directed graphs},
in \emph{In and Out of Equilibrium 2}, Progr. Probab. \textbf{60} (2008), 331--364.
\bibitem{DS}
M.~Dukes and T.~Selig,
\href{https://www.mat.univie.ac.at/~slc/wpapers/s77dukes.pdf}{Decomposing recurrent states of the Abelian sandpile model},
\emph{S\'eminaire Lotharingien de Combinatoire} \textbf{77} (2018), B77g, 25~pp.
\bibitem{FLP}
A.~Fey, L.~Levine and Y.~Peres,
\href{https://doi.org/10.1007/s10955-009-9899-6}{Growth rates and explosions in sandpiles},
\emph{J. Stat. Phys.} \textbf{138} (2010), 143--159.
\bibitem{AVV}
C.~A. Alfaro, C.~E. Valencia and M.~C. Vargas,
\href{https://arxiv.org/pdf/2008.13672v1}{Computing sandpile configurations using integer linear programming},
arXiv:2008.13672v1 (2020).
\bibitem{GL}
Y.~Gao and R.~Li,
\href{https://doi.org/10.1016/j.dam.2020.08.028}{Compatible recurrent identities of the sandpile group and maximal stable configurations},
\emph{Discrete Appl. Math.} \textbf{288} (2021), 123--137.
\bibitem{KW}
A.~Kassel and D.~B. Wilson,
\href{https://doi.org/10.4169/amer.math.monthly.123.1.19}{The looping rate and sandpile density of planar graphs},
\emph{Amer. Math. Monthly} \textbf{123} (2016), 19--39.
\bibitem{Merino}
C.~Merino L\'opez,
\href{https://doi.org/10.1007/BF02558479}{Chip firing and the Tutte polynomial},
\emph{Ann. Comb.} \textbf{1} (1997), 253--259.
\bibitem{Lin}
E.~Lindenstrauss,
\href{https://doi.org/10.1007/s002220100162}{Pointwise theorems for amenable groups},
\emph{Invent. Math.} \textbf{146} (2001), 259--295.
\bibitem{Harris}
T.~E. Harris,
\href{https://doi.org/10.1017/S0305004100034241}{A lower bound for the critical probability in a certain percolation process},
\emph{Proc. Cambridge Philos. Soc.} \textbf{56} (1960), 13--20.
\bibitem{GHK}
G.~R. Grimmett, A.~E. Holroyd and G.~Kozma,
\href{https://doi.org/10.1017/S030500411300073X}{Percolation of finite clusters and infinite surfaces},
\emph{Math. Proc. Cambridge Philos. Soc.} \textbf{156} (2014), 263--279.
\end{thebibliography}
\end{document}